\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs}
\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Dimension-free spectral norm bound for weighted Rademacher matrices},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\DeclareMathOperator{\tr}{tr}

\title{Dimension-free spectral norm bound for weighted Rademacher matrices}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
The spectral norm of a random matrix with independent entries can depend
strongly on the distribution of the entries, even for a fixed variance
profile. For every real coefficient matrix with independent Rademacher
signs, we show that the expected spectral norm is comparable, with
universal constants, to the sum of the maximal Euclidean row and column
norms and the maximum of a trimmed weak moment over deletion scales.
At scale \(k\), the moment is taken at order \(\log(k+1)\) after
optimally deleting at most \(k\) indices, using the same set for rows
and columns. This proves a conjecture
of Lata{\l}a and \'Swi\k{a}tkowski and gives a two-sided estimate for
arbitrary circulant profiles. The main estimate controls the normalized
trace moment at every even order by the row and column norms and the
weak bilinear moment of the same order. Its proof records the edges of
odd multiplicity along a walk and uses hypercontractivity to bound the
resulting operator on each fixed vertex set.
\end{abstract}

\vspace{4pt}
{\small
}

\section{Introduction}\label{sec:intro}

Let \(A=(a_{ij})_{i,j\in[n]}\) be a real deterministic matrix, where
\([n]=\{1,\ldots,n\}\), and let
\(X_A=(a_{ij}\varepsilon_{ij})_{i,j\in[n]}\), with independent uniform
signs \(\varepsilon_{ij}\). Its entry variances are \(a_{ij}^{2}\), with
no restriction on their arrangement or relative sizes.
We write \(\|\cdot\|\) for the Euclidean operator norm and put
\begin{align*}
 d_{\mathrm r}(A)&=\max_{i\in[n]}
            \left(\sum_{j=1}^n a_{ij}^2\right)^{1/2},
 &
 d_{\mathrm c}(A)&=\max_{j\in[n]}
            \left(\sum_{i=1}^n a_{ij}^2\right)^{1/2},\\
 D(A)&=d_{\mathrm r}(A)+d_{\mathrm c}(A),
 &
 \sigma(A)&=\max\{d_{\mathrm r}(A),d_{\mathrm c}(A)\}.
\end{align*}
The Euclidean lengths of the rows and columns of \(X_A\) are deterministic.
In particular \(\|X_A\|\ge \sigma(A)\) for every realization.

For \(q>0\), write \(\|Z\|_{L^q}=(\E|Z|^q)^{1/q}\) and define the
weak bilinear moment
\[
 R_A(q)=\sup_{\|s\|_2,\|t\|_2\le 1}
                   \|s^{\mathsf T}X_A t\|_{L^q}.
\]
Let \(A[J]\) be the principal submatrix on \(J\subseteq[n]\), with
\(R_{A[\varnothing]}(q)=0\). All logarithms are natural. Define
\begin{equation}\label{eq:deletion-functional}
 W(A)=\max_{1\le k\le n}
       \min_{\substack{I\subseteq[n]\\ |I|\le k}}
       R_{A[[n]\setminus I]}(\log(k+1)).
\end{equation}
For each \(k\), the same set \(I\) of labels is removed from both the
rows and the columns. The set may depend on \(k\).

\begin{theorem}[Lata{\l}a--\'Swi\k{a}tkowski conjecture]\label{thm:main}
There exist absolute constants \(c,C>0\) such that for every \(n\ge1\)
and every real \(n\times n\) matrix \(A\),
\begin{equation}\label{eq:main}
 c\bigl(D(A)+W(A)\bigr)\le \E\|X_A\|
                              \le C\bigl(D(A)+W(A)\bigr).
\end{equation}
\end{theorem}

This is Conjecture~1.2 of Lata{\l}a and
\'Swi\k{a}tkowski \cite{LatalaSwiatkowski}. They proved the lower
bound in their Theorem~1.1.

Nonasymptotic operator-norm bounds for nonhomogeneous random matrices have
been developed through moment methods, matrix concentration, and free
probability \cite{Latala2005,Tropp2012,BandeiraVanHandel2016,VanHandel2017,Vershynin2018,BandeiraBoedihardjoVanHandel2023}.
In particular, the Gaussian matrix with the same entry variances admits a
dimension-free norm characterization \cite{LatalaVanHandelYoussef}. Gaussian comparison
can overestimate the Rademacher norm by an unbounded factor. For \(A\)
equal to the identity matrix, \(\|X_A\|=1\). The corresponding Gaussian
norm is the maximum of \(n\) independent absolute standard Gaussians,
with expectation of order \(\sqrt{\log n}\) as \(n\) grows.
The row and column norms alone can underestimate the scale. Take a block
diagonal \(A\) with \(2^{m^2}\) copies of the \(m\times m\) all-ones
matrix. Then \(D(A)=2\sqrt m\). Each signed block has probability
\(2^{-m^2}\) of being all positive, and the block events are independent.
With probability at least \(1-e^{-1}\), some block has norm \(m\).
Since each block has Frobenius norm \(m\), the expected norm is of order
\(m\). The weak moment in \eqref{eq:deletion-functional} accounts for the
likelihood of a large bilinear form across the surviving indices.

For arbitrary real weights, Lata{\l}a
\cite[Theorem~1.9]{Latala} obtained the upper bound with a
triple-logarithmic factor and established a bound without this loss for
binary weights. Meller \cite[Theorem~1.1]{Meller} treated independent
symmetric entries whose \(L^{2q}\) moments are uniformly bounded by a
constant times their \(L^q\) moments for \(q\ge1\), obtaining a comparison
with a power of an iterated logarithm. The upper bound in
\eqref{eq:main} is uniform over all real weight profiles.

The circulant case gives a formula without the minimization in
\eqref{eq:deletion-functional}. Here it is the coefficient matrix that
is circulant, and its entries still receive independent signs.

\begin{corollary}\label{cor:circulant}
Let \(b=(b_0,\ldots,b_{n-1})\) be any real profile and set
\(a_{ij}=b_{i-j\bmod n}\). With universal constants \(c_1,C_1>0\),
\begin{equation}\label{eq:circulant}
 c_1\bigl(\|b\|_2+R_A(\log(n+1))\bigr)
 \le \E\|X_A\|
 \le C_1\bigl(\|b\|_2+R_A(\log(n+1))\bigr).
\end{equation}
\end{corollary}

\begin{proof}
Here \(D(A)=2\|b\|_2\). Taking the empty deletion set at each scale
and using monotonicity of \(L^q\) gives \(W(A)\le R_A(\log(n+1))\).
The upper bound follows from Theorem~\ref{thm:main}. The lower bound
is the lower estimate of \cite[Theorem~1.3]{LatalaSwiatkowski}, whose
upper estimate for arbitrary \(b\) has a double-logarithmic factor.
\end{proof}

We prove the following estimate at every even order. Let \(H\) denote
the symmetric dilation of \(X_A\).

\begin{theorem}\label{thm:trace}
For every real \(n\times n\) matrix \(A\) and every integer \(p\ge1\),
\begin{equation}\label{eq:trace}
 \left(\frac{\E\tr H^{2p}}{2n}\right)^{1/(2p)}
                   \le 2\sigma(A)+18e^2 R_A(2p).
\end{equation}
In particular, \(\bigl\|\|X_A\|\bigr\|_{L^{2p}}\) is bounded by the
right-hand side of \eqref{eq:trace} times \((2n)^{1/(2p)}\).
\end{theorem}

Lata{\l}a \cite[Remark~1.4]{Latala} proposed estimating a trace
moment at logarithmic order. In the trace expansion, sign averaging
retains the walks in which every edge is used an even number of times
(see \cite[Theorem~3.1]{ChenVanDamBu} for the unweighted identity).
We represent the weighted sum by an operator whose states record the
current vertex and the edges used an odd number of times. Each
transition that enlarges the set of vertices represented in the state
has a uniquely determined predecessor. This gives an operator bound
from the row and column lengths. The remaining transitions preserve
the vertex set, which has at most \(p+1\) vertices. On each such set
the operator is a compression of multiplication by the random
dilation on the sign cube. A sphere net and hypercontractivity give
the weak moment term.

At logarithmic order, \eqref{eq:trace} gives an expectation bound
in terms of \(D(A)+R_A(\log(n+1))\). The
decomposition and permutation argument of
\cite[Remark~4.5]{LatalaSwiatkowski} reduces the simultaneous deletion
estimate to controlling untrimmed blocks at comparable logarithmic
orders. We give the details in Section~\ref{sec:deletion}.
The Gaussian bound enters there on the entries between separated layers,
where the construction controls their magnitudes.

\section{The even-order trace estimate}\label{sec:trace}

\subsection{Lifting the walks}\label{sec:lift}

Take the dilation
\[
 H=\begin{pmatrix}0&X_A\\ X_A^{\mathsf T}&0\end{pmatrix}.
\]
Its operator norm equals \(\|X_A\|\), as follows by squaring \(H\).
Let \(G=(V,E)\) be its support graph, a simple bipartite graph with
one copy of \([n]\) on each side. An edge \(e=\{u,v\}\) has entry
\(a_e\varepsilon_e\) at both \((u,v)\) and \((v,u)\). These signs
are independent over edges and
\begin{equation}\label{eq:vertex-variance}
 \sum_{e\ni v}a_e^2\le \sigma(A)^2\qquad(v\in V).
\end{equation}
For \(F\subseteq E\), let \(V(F)\) be its set of incident vertices
and \(\partial F\) its set of odd-degree vertices.

Fix a root \(r\in V\) and an integer \(p\ge1\). Use the states
\[
 \mathcal S_r=\{(v,F):v\in V,\ F\subseteq E,\ |F|\le p,\
                        \partial F=\{r\}\mathbin{\triangle}\{v\}\},
\]
where \(\triangle\) denotes symmetric difference. Define \(K\) on
\(\ell_2(\mathcal S_r)\) by a transition of weight \(a_e\) from
\((v,F)\) to \((u,F\triangle\{e\})\) when \(e=\{v,u\}\) and the
destination is a state. All other entries are zero. Toggling \(e\)
is an involution, so \(K\) is symmetric. Put
\(\omega=(r,\varnothing)\).

In the expansion of \((H^{2p})_{rr}\), the expected sign product
is zero unless every edge in the closed walk occurs an even number
of times. For a surviving walk let \(F_t\) be the set of edges used
an odd number of times through time \(t\). Each edge in \(F_t\)
must appear at least once by time \(t\) and at least once afterwards.
Thus \(|F_t|\le \min(t,2p-t)\). Moreover, toggling an edge toggles
the parity at its two endpoints. Starting with \(F_0=\varnothing\),
this gives
\(\partial F_t=\{r\}\triangle\{v_t\}\), where \(v_t\) is the current
vertex. Hence the walk lifts to a unique length-\(2p\) walk from
\(\omega\) to \(\omega\) in \(K\), with the same coefficient product.
Conversely, such a walk in \(K\) projects to a closed walk from
\(r\) with every edge used evenly, since its final parity set is
empty. We obtain
\begin{equation}\label{eq:rooted}
 \E(H^{2p})_{rr}=(K^{2p})_{\omega\omega}\le \|K\|^{2p}.
\end{equation}

\subsection{Transitions that enlarge the vertex set}\label{sec:growth}

For a state \((v,F)\) set \(S=\{r,v\}\cup V(F)\). We have
\begin{equation}\label{eq:vertex-count}
 |S|\le |F|+1\le p+1.
\end{equation}
Indeed, when \(v\ne r\), the two vertices \(r,v\) have positive odd
degree in \(F\), and every other vertex of \(S\) has positive even
degree. The degree sum is at least \(2|S|-2\). When \(v=r\),
all vertices of \(V(F)\) have degree at least two, and adjoining the
root adds at most one vertex. This argument also covers disconnected
edge sets and \(F=\varnothing\).

Consider an edge-adding transition from \((v,F)\) to
\((u,F')\) with \(F'=F\cup\{\{v,u\}\}\). Since the added edge
retains \(v\) in the new vertex set, that set is \(S\cup\{u\}\).
Let \(T\) consist of the transitions for which \(u\notin S\), with
destinations indexing rows and sources indexing columns. In a destination
\((u,F')\) of such a transition, \(u\ne r\) and the added edge is the
unique edge of \(F'\) incident with \(u\). Its other endpoint determines
\(v\), and deleting it recovers \(F\). Every row of \(T\) therefore has
support in at most one column. The columns are orthogonal and their
squared norms are bounded by \eqref{eq:vertex-variance}. Thus
\begin{equation}\label{eq:growth}
 \|T\|\le \sigma(A).
\end{equation}
The edge-deleting transitions that change \(S\) are exactly the
reverses of the transitions of \(T\). Consequently
\(K-T-T^{\mathsf T}\) is the direct sum of operators \(K_S\) indexed
by the vertex sets \(S\) of the states, with \(K_S\) acting on the
states with that \(S\).

\subsection{Walsh compression and the weak moment}\label{sec:walsh}

For a fixed \(S\), let \(E(S)\) be the edges with both endpoints in
\(S\) and let \(\Omega_S=\{-1,1\}^{E(S)}\) with uniform product
measure. Let \(H_S(\eta)\) be the restriction of the dilation to \(S\)
using the signs \(\eta\in\Omega_S\). For \(F\subseteq E(S)\), use the
Walsh character \(\chi_F(\eta)=\prod_{e\in F}\eta_e\), with
\(\chi_{\varnothing}=1\).
Embed the states in the block for \(S\) as \(e_v\chi_F\) in
\(L^2(\Omega_S;\mathbb R^S)\), where \(e_v\) is the coordinate unit
vector. These functions are orthonormal. The multiplication operator
\(f(\eta)\mapsto H_S(\eta)f(\eta)\) has coefficient between two of
these basis functions equal to
\(a_e\E[\chi_{F'}\eta_e\chi_F]\) when \(e=\{v,u\}\in E(S)\),
and zero when there is no edge. By character orthogonality the
coefficient at an edge is \(a_e\) if \(F'=F\triangle\{e\}\), and
zero otherwise. Thus \(K_S\) is exactly the compression of this
multiplication operator to the span of the states.

Set \(q=2p\), \(q'=q/(q-1)\), and \(b=2q'\). Every component
\(f_v\) of a function \(f\) in the span has Fourier degree at most \(p\).
The Bonami--Beckner inequality \cite[Theorem~4.1]{DeWolf} gives
\(\|f_v\|_{L^b}\le (b-1)^{p/2}\|f_v\|_{L^2}\). To see this,
take the noise operator with parameter
\(\rho=(b-1)^{-1/2}\), which multiplies \(\chi_F\) by
\(\rho^{|F|}\). Invert it on the degrees at most \(p\) at an
\(L^2\) cost of at most \(\rho^{-p}\), and apply its
\(L^2\)-to-\(L^b\) bound to the inverse image.
By the triangle inequality in \(L^{q'}\),
\begin{align}
 \bigl\|\|f\|_2^2\bigr\|_{L^{q'}}
 &\le \sum_{v\in S}\|f_v\|_{L^b}^{2}
 \le (b-1)^p\sum_{v\in S}\|f_v\|_{L^2}^{2}
 \le e^2\E\|f\|_2^2. \label{eq:hypercontractivity}
\end{align}
The last inequality uses
\(b-1=1+2/(2p-1)\) and \(2p/(2p-1)\le2\).
H\"older's inequality now yields
\begin{equation}\label{eq:holder}
 |\E f^{\mathsf T}H_S f|
 \le e^2\bigl\|\|H_S\|\bigr\|_{L^{2p}}\E\|f\|_2^2.
\end{equation}

To bound the remaining factor, choose a \(1/4\)-net \(\mathcal N\)
of the Euclidean unit sphere in \(\mathbb R^S\) with
\(|\mathcal N|\le9^{|S|}\). A maximal \(1/4\)-separated subset is
such a net, by comparing the volumes of disjoint balls of radius
\(1/8\) about its points with a ball of radius \(9/8\). For a
symmetric \(M\), approximating a unit eigenvector for the eigenvalue
of largest magnitude by a net point incurs a quadratic-form error
at most \(\|M\|/2\). It follows that
\(\|M\|\le 2\max_{z\in\mathcal N}|z^{\mathsf T}Mz|\).
For \(z\) on the sphere, let \(s,t\) be its two side vectors,
extended by zero to the full index sets. The form
\(z^{\mathsf T}H_S z\) has the distribution of
\(2s^{\mathsf T}X_A t\). Since \(2\|s\|_2\|t\|_2\le1\),
its \(L^{2p}\) norm is at most \(R_A(2p)\). Bounding the
\(2p\)-th power of the maximum by the sum gives
\begin{equation}\label{eq:net}
 \bigl\|\|H_S\|\bigr\|_{L^{2p}}
 \le 2\cdot 9^{|S|/(2p)}R_A(2p)\le 18R_A(2p),
\end{equation}
where \eqref{eq:vertex-count} ensures \(|S|\le p+1\le2p\).

The quadratic-form characterization of the norm of a symmetric
operator, applied to \eqref{eq:holder} and \eqref{eq:net}, gives
\(\|K_S\|\le18e^2 R_A(2p)\) for every block. Together with
\eqref{eq:growth}, this bounds \(\|K\|\) by
\(2\sigma(A)+18e^2R_A(2p)\), independently of \(r\).
Summing \eqref{eq:rooted} over the \(2n\) roots proves
\eqref{eq:trace}. Since \(H^{2p}\) is positive semidefinite,
\(\|X_A\|^{2p}=\|H\|^{2p}\le\tr H^{2p}\). This proves the
operator norm estimate of Theorem~\ref{thm:trace}.

\section{The simultaneous deletion bound}\label{sec:deletion}

We first record two facts about the weak moments. For \(q\ge t>1\),
\begin{equation}\label{eq:moment-comparison}
 R_B(q)\le \left(\frac{q-1}{t-1}\right)^{1/2} R_B(t).
\end{equation}
For fixed vectors the bilinear form is a homogeneous degree-one
Rademacher polynomial, so the noise operator with parameter
\(\sqrt{(t-1)/(q-1)}\) acts on it by that scalar.
The \(L^t\)-to-\(L^q\) Bonami--Beckner inequality therefore proves
\eqref{eq:moment-comparison}. Also, taking a submatrix decreases
\(R_B(q)\) by extension of the vectors by zero. For \(q\ge1\), setting
entries of \(B\) to zero can only decrease \(R_B(q)\), since for fixed
vectors the resulting form is a conditional expectation over the
discarded signs and Jensen's inequality applies.

For example, if \(n\ge2\), take \(p=\lceil\log(2n)\rceil\)
and \(t=\log(n+1)>1\). Then \((2n)^{1/(2p)}\le e^{1/2}\)
and \((2p-1)/(t-1)\) is bounded by an absolute constant, since
\(2p-1\le 2t+2\log 2+1\) and \(t\ge\log 3\).
Thus \(\E\|X_A\|\le C(\sigma(A)+R_A(\log(n+1)))\).
This estimate holds also for \(n=1\), since
\(\|X_A\|=|a_{11}|=\sigma(A)\).

\subsection{Nested index sets}\label{sec:nested}

We use the block decomposition of
\cite[Remark~4.5]{LatalaSwiatkowski}.
Write \(\sigma=\sigma(A)\) and \(W=W(A)\), and suppose \(\sigma>0\),
since otherwise \(A=0\).
For \(j\ge0\), put \(N_j=16^{2^j}\) and \(L_j=N_j/8\).
Start with any \(I_0\subseteq[n]\) of size \(\min(n,N_0)\).
Whenever \(N_j<n\), choose a set \(J_j\subseteq[n]\) of size at
most \(N_j\) attaining the minimum in \eqref{eq:deletion-functional}
at \(k=N_j\).
Construct \(I_{j+1}\) of size \(\min(n,N_{j+1})\) by taking
the union of \(I_j\), \(J_j\), and the indices of the \(L_j\)
largest entries in absolute value in each row and each column
with label in \(I_j\). Break ties by index and add any further
indices needed to reach the prescribed size. The union has size
at most \(2N_j+2N_jL_j\le N_j^2=N_{j+1}\), so the construction
is possible. Once \(I_j=[n]\), use that set at every later stage.

For \(i\in I_j\) and \(h\notin I_{j+1}\), the chosen
\(L_j\) entries in row \(i\) have magnitudes at least
\(|a_{ih}|\), and the chosen entries in column \(i\) have magnitudes
at least \(|a_{hi}|\). Hence
\begin{equation}\label{eq:outside}
 \max\{|a_{ih}|,|a_{hi}|\}\le \sigma/\sqrt{L_j}
       \qquad(i\in I_j,\ h\notin I_{j+1}).
\end{equation}
Let \(I_{-1}=\varnothing\) and \(P_j=I_j\setminus I_{j-1}\).
These layers partition \([n]\). Split \(A\) into four masks.
One keeps the squares \(P_j\times P_j\). Two more keep only
the pairs \(P_j\times P_{j+1}\) and \(P_{j+1}\times P_j\),
with even \(j\) and with odd \(j\), respectively.
The fourth mask \(B_*\) keeps the entries between \(P_j\) and
\(P_k\) for \(|j-k|\ge2\). Within each of the first three masks
the constituent blocks act on disjoint principal index sets.

\subsection{Diagonal and adjacent layers}\label{sec:adjacent}

Consider a nonempty constituent block \(B\) starting at \(P_j\),
on \(P_j\) or on \(P_j\cup P_{j+1}\). Its size is at most
\(N_{j+1}\). For \(j=0,1\) the row norm bound gives
the pointwise Frobenius estimate \(\|X_B\|\le\sqrt{N_2}\,\sigma\).
Set \(p_j=\lceil\log(2N_{j+1})\rceil\) and \(q_j=2p_j\) for
all \(j\ge0\).

If \(j\ge2\) and \(P_j\ne\varnothing\), then \(n>N_{j-1}\),
and every block index is outside \(I_{j-1}\supseteq J_{j-2}\).
Writing \(t_j=\log(N_{j-2}+1)\), the defining property of
\(J_{j-2}\) and the submatrix and mask inequalities yield
\begin{equation}\label{eq:block-weak}
 R_B(t_j)\le R_{A[[n]\setminus J_{j-2}]}(t_j)\le W .
\end{equation}
Here \(2<t_j\le q_j\le18t_j\). Indeed, if \(x=N_{j-2}\ge16\)
then \(N_{j+1}=x^8\), so \(t_j\le 2\log(2x^8)\le q_j\) and
\[
 q_j\le 16\log x+2\log 2+2\le18\log x\le18t_j .
\]
It follows from \eqref{eq:moment-comparison} that
\(R_B(q_j)\le6W\).
Theorem~\ref{thm:trace}, with \(\sigma(B)\le\sigma\) and
\((2N_{j+1})^{1/q_j}\le e^{1/2}\), gives a universal \(K_0\)
such that
\begin{equation}\label{eq:block-moment}
 \bigl\|\|X_B\|\bigr\|_{L^{q_j}}\le K_0(\sigma+W).
\end{equation}
Enlarging \(K_0\) covers \(j=0,1\) by the Frobenius bound.

The norm of each of these three signed masks is the maximum of
its constituent block norms, with at most one block per starting
index \(j\) in each mask. By Markov's inequality and the union
bound, for \(u\ge2\),
\begin{equation}\label{eq:block-tail}
 \Prob\{\text{maximum block norm}>uK_0(\sigma+W)\}
 \le \sum_{j\ge0}u^{-q_j}
 \le \sum_{j\ge0}u^{-j-2}\le 2u^{-2}.
\end{equation}
We used \(q_j\ge j+2\), which follows from
\(\log N_{j+1}=2^{j+1}\log16\). Integrating the bound, with
probability bounded by one below \(u=2\), gives an expected norm
of at most \(3K_0(\sigma+W)\) for each mask.

\subsection{Separated layers}\label{sec:separated}

Order the indices by increasing layer and interleave the two copies
of each index in the dilation of \(X_{B_*}\). Each copy of an index
in \(P_j\) has position \(r\le2N_j\). For a row in layer \(j\ge2\),
every entry of the dilation has magnitude at most
\(\sigma/\sqrt{L_{j-2}}\). For a nonzero entry whose other endpoint
lies in \(P_k\) with \(k\le j-2\), use \eqref{eq:outside} at
stage \(j-2\), since the earlier endpoint is in \(I_{j-2}\)
and the later one is outside \(I_{j-1}\). If \(k\ge j+2\),
use \eqref{eq:outside} at stage \(j\) to obtain the stronger
bound \(\sigma/\sqrt{L_j}\). For \(j=0,1\) the row maximum
is at most \(\sigma\).

Let \(m_r\) be the largest entry magnitude in row \(r\) in this
order. For \(j\ge2\), we have
\(\log(2N_j)\le5\log N_{j-2}\) and \(L_{j-2}=N_{j-2}/8\).
Using \(\log N_{j-2}\le N_{j-2}\), and \(r\le512\) for the
first two layers, gives
\begin{equation}\label{eq:row-maxima}
 \max_r m_r\sqrt{\log r}\le \sqrt{40}\,\sigma .
\end{equation}
The same estimate holds for the decreasing rearrangement
\(m_r^\downarrow\). Indeed, at least \(r\) rows have maximum at
least \(m_r^\downarrow\), so one of these rows occupies a position
\(s\ge r\) in the layer order, and \(m_s\sqrt{\log s}\) bounds
\(m_r^\downarrow\sqrt{\log r}\).

We use the Gaussian estimate of Lata{\l}a, van Handel and
Youssef \cite[Theorem~3.9]{LatalaVanHandelYoussef}. For a symmetric
matrix of coefficients \((b_{rs})\), with independent standard
Gaussian multipliers on and above the diagonal and the entries
reflected below it, the expected norm is at most an absolute
constant times
\begin{equation}\label{eq:gaussian}
 \max_r\left(\sum_s b_{rs}^2\right)^{1/2}
                  +\sup_{r\ge1}m_r^\downarrow\sqrt{\log r},
\end{equation}
where \(m_r^\downarrow\) are the decreasingly ordered row maxima
of \((|b_{rs}|)\). A finite matrix is covered by extending it
with zero entries. Apply this result to the dilation coefficients
of \(B_*\). The first term in \eqref{eq:gaussian} is at most
\(\sigma\), and the second is bounded by \eqref{eq:row-maxima}.
To transfer the estimate to signs, write each Gaussian as an
independent sign times its magnitude. Conditional on the signs,
the mean of the Gaussian matrix is the signed dilation times
\(\E|g|\), for \(g\) standard Gaussian. Convexity of the operator
norm then bounds \(\E\|X_{B_*}\|\) by \(1/\E|g|\) times the
Gaussian expected norm. In particular
\(\E\|X_{B_*}\|\le C_*\sigma\) for an absolute \(C_*\).

Summing the four mask bounds gives
\(\E\|X_A\|\le C(\sigma(A)+W(A))\).
Since \(\sigma(A)\le D(A)\), this is the upper bound of
Theorem~\ref{thm:main}. The lower bound is
\cite[Theorem~1.1]{LatalaSwiatkowski}, with the same functional
\eqref{eq:deletion-functional}.

\section*{Data and code availability}
This paper is a theoretical mathematical proof; no empirical datasets were generated or analyzed.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}